\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The lower fluctuation of the smaller invariant factor in cubic constant gluing},pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\vp}{v_3}
\newcommand{\ct}{\operatorname{cont}}
\newcommand{\flo}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\cei}[1]{\left\lceil #1\right\rceil}
\begin{document}
\begin{center}
{\LARGE\bfseries The lower fluctuation of the smaller invariant factor in cubic constant gluing\par}
\medskip Robert Barritz\\
Prepared with substantive AI assistance\\
\smallskip Preprint \(\cdot\) Version 1 \(\cdot\) 1 December 2026
\end{center}
\begin{abstract}
For powers of the three polynomials \(X,F(X),F(F(X))\), with \(F=X^3-3X^2+3\), consider the obstruction to lifting three pairwise compatible constants over the \(3\)-adic integers. Write its smaller invariant factor as \(3^{d_B}\) for common power \(B\). The leading term of \(d_B\) is \(B/9\). We prove that the lower limit of the fluctuation, after division by the base-three logarithm of the common power, is exactly minus one. The main step applies a single integral row operation to both coefficient columns. It isolates a binomial coefficient in the second column while forcing the first column to be more divisible, uniformly over all scalar eliminations. Local estimates at deeply divisible parameters complete the lower bound. A periodic ternary family attains it asymptotically.
\end{abstract}
\noindent\textbf{Assurance status.}
All proved results in this paper are formalized and verified in Lean. The exact endpoint is established by formal proof. The local bounds were verified for the eligible centers and depth threshold used in the global argument. The cited local notes also give results under their own hypotheses. Codex, an AI system, independently checked the formal statements and rebuilt the proof in stages. AI systems developed and examined the mathematics under the direction of Robert Barritz. A qualified human mathematical reading has not been documented.

\section{The obstruction and its lower endpoint}
Let \(R=\Z_3\), \(\mathcal O=R[[X]]\), \(F(X)=X^3-3X^2+3\), and let \(B\) be a positive integer. Set \(I_0=(X^B)\), \(I_1=(F(X)^B)\), \(I_2=(F(F(X))^B)\) in \(\mathcal O\). A triple \((c_0,c_1,c_2)\in R^3\) is pairwise compatible if \(c_i-c_j\in I_i+I_j\) for every pair. It lifts if some \(f\in\mathcal O\) has \(f-c_i\in I_i\) for every \(i\). The quotient of the lattice of compatible triples by the lattice of lifts is \(G_B\). Its invariant exponents satisfy
\[
 G_B\simeq R/(3^{d_B})\oplus R/(3^{t_B}),\qquad 0\le d_B\le t_B .
\]
An exponent zero denotes a trivial summand. Our first paper \cite[Theorems 1.1 and 3.1]{first} gives a two-column description for general Eisenstein iterates and bounds the smaller exponent by \(B/9+O(\log B)\) in this cubic. Here we ask how far \emph{below} \(B/9\) it can fall infinitely often.

\begin{theorem}\label{main}
For this cubic,
\[
 \liminf_{B\to\infty}\frac{d_B-B/9}{\log_3 B}=-1 .
\]
\end{theorem}
There are two inequalities. To bound the loss for every \(B\), we must control how nearly one of two primitive columns can become a multiple of the other. An individual summand of low valuation does not suffice: other terms in its row may cancel it. We construct an integral combination of retained rows with a unique term of least valuation, even after a scalar multiple of the first column is subtracted. Where an integer close to \(B+N\) is highly divisible by three, five local estimates give the required bound instead. For the reverse inequality we exhibit inputs with repeating ternary digits. The proof uses finite coefficient truncations, the elementary divisor theorem over \(R\), and valuations of binomial coefficients. The larger exponent enters through the first-column bound \(\sigma\le3\Delta/2\) in \S2. Section~2 identifies the loss to bound. Section~3 treats modest local valuations, and Section~4 treats deep divisibility. Section~5 combines the estimates with an earlier bound for the intermediate range and then exhibits the family attaining the endpoint.

\section{Two coefficient columns}\label{notation}
Write \(\vp(3)=1\), \(\vp(0)=+\infty\). For a retained vector \(V\) let \(\ct(V)\) be its minimum coefficient valuation. Put
\[
 N=\flo{(B-1)/3},\quad r=B-3N\in\{1,2,3\},\quad
 J=\flo{(B+N)/3},\quad q=B+N-3J.
\]
Write \(U_i=\binom{B+i-1}{i}\). Throughout the uniform estimate we take \(B\ge3^{12}\). Define
\[
 L_0=\flo{(B-1)/2},\quad Y=B+L_0-1,\quad C=\flo{\log_3 Y},\quad
 \ell=\cei{\log_3(C+2)}.
\]
The divisibility required of two compatible constants is their pair contact. The pair calculation \cite[(1.1)]{first} gives \(H=\max_{0\le j\le N}(j-\vp(U_j))\) and the deficit \(\Delta=N-H\). Every term defining \(H\) is at most \(N\), so \(\Delta\ge0\). The term \(j=N\) gives \(\Delta\le\vp(U_N)\le C\): the number of carries forming a binomial coefficient with top at most \(Y\) is at most \(C\), by the factorial valuation formula.

Here are the two columns used below. Brackets discard all degrees at least \(B\). Set \(T=X^3/3-X^2\) and \(\mathcal Q(T)=(1+T)(1+9T(1+T)^2)\). Before changing row signs their normalized vectors are
\begin{align}
 A &= 3^N[\mathcal Q(T)^{-B}]_{<B},&
 G &= 3^{-(B-J)}\Big[\sum_{j\ge0} P_j T^j\Big]_{<B},\label{cols}\\
 P_j&=(-1)^{B+j}\sum_{i=\cei{(B+j)/3}}^{L_0}
        9^i U_i\binom{i-j-1}{B-2i-1}. \nonumber
\end{align}
Only ordinary binomial supports are used. The integral normalization and the formula for \(P_j\) follow from the two-column reduction specialized to this cubic; the coefficient derivation is supplied in \cite{columns}. Put \(\sigma=\ct(A)\), \(\tau=\ct(G)\), and let \(\beta\) be the largest content of \(3^{-\tau}G-\lambda 3^{-\sigma}A\), \(\lambda\in R\). For a unit coordinate of the primitive first column, canceling that coordinate attains the minimum valuation of the two-row minors: with that pivot the other residual coordinates are exactly the pivot minors times a unit, and every minor is an integral combination of the pivot minors. Conversely, if a residual is divisible by \(3^k\), so is every minor. The two-column formulas of Proposition~3.3, (3.8)--(3.9), give the pivot identity and \(t_B-B=\Delta-\sigma\). Theorem~4.1, (4.1), at degree three gives \(t_B-B\ge-\Delta/2\) \cite{first}. Together with the integrality of \(A\) these yield
\begin{equation}\label{loss}
 d_B=\max\{0,J-N-(\tau+\beta-\Delta)\},\qquad
 0\le\sigma\le\Delta+\flo{\Delta/2}.
\end{equation}
When the second column vanishes, the quotient is cyclic and \(d_B=0\); no primitive second column is needed. Here \(B-J=B-\lfloor(4B-1)/9\rfloor=\lceil(5B+1)/9\rceil=\nu_0\), the normalization in the local notes. In the unscaled notation \(d_B=\max(0,B-H-\nu-\beta)\) with \(\nu=B-J+\tau\). Thus the quantity to control is the \emph{combined} loss \(\tau+\beta-\Delta\).

Our division into cases measures how divisible the integers close to \(B+N\) can be:
\[
 \kappa=\max_{\substack{a\in\Z,\ |a|\le8(C+2)\\B+N-a>0}}\vp(B+N-a),
 \qquad L=\kappa-1 .
\]
For the stated range of \(B\), \(B> (2/3)3^C\ge12000(C+2)+100\).
The second inequality starts at \(C=12\) and persists on increasing \(C\). Thus \(B+N+8(C+2)\le Y\), since \(Y-(B+N)\ge(B-10)/6\). The interval contains a multiple of three and \(1\le\kappa\le C\).

\section{A retained coefficient that survives elimination}\label{shallow}
\begin{proposition}\label{shallowprop}
For \(B\ge3^{12}\) and \(L\le C/2\),
\[
 \tau+\beta-\Delta\le C+2L+1-\Delta/4 .
\]
\end{proposition}
\subsection{Finding and moving a diagonal coefficient}
We use one elementary estimate repeatedly. An interval of \(v\) consecutive positive integers contains either \(\lfloor v/3^i\rfloor\) or \(\lfloor v/3^i\rfloor+1\) multiples of \(3^i\). Its product therefore has valuation between \(\vp(v!)\) and \(\vp(v!)+M\), where \(M\) is the largest individual valuation in that interval. In a ratio of two such products the valuation lies between minus the denominator maximum and the numerator maximum. This controls a whole ratio without charging its largest loss once per factor.

Define the minimum over retained diagonal sources
\[
 m=\min_{0\le s\le J-\cei{B/3}}\{s+\vp(U_{J-s})\}.
\]
Choose a minimizer \(s_0\). The source \(s=0\) and the carry bound give \(s_0\le m\le\vp(U_J)\le C\).
We will also need the estimate
\begin{equation}\label{content}
 m\le\tau+L .
\end{equation}
To prove it, multiply row \(d\) of both columns by \((-1)^d\) and the second column by \((-1)^B\). These unit changes preserve the optimization over \(\lambda\). In \eqref{cols}, set the source \(i=J+v\), the inner power \(j=N+u\ge0\) on the binomial support, and the retained degree \(d=3N-h\). Expanding \(T^j\) gives the signed-normalized summand
\[
 3^{w} U_{J+v}\binom{N+u}{h+3u}
 \binom{J-N-1+v-u}{3v-q-u},\qquad w=h+2u+2v-q .
\]
Here \(h\ge1-r\). If \(v\le0\), ordinary support forces \(u\le3v-q\), \(h\ge-3u\), and \(J+v\ge\lceil B/3\rceil\). Thus \(w\ge-v\) and the summand has valuation at least \(m\). If \(v\ge1\), then \(h+2u\ge0\), by \(h\ge-3u\) for \(u\le0\) and \(h\ge-2\) for \(u\ge1\). Hence \(w\ge2v-q\ge0\).
For \(1\le v\le C+1\) the rising ratio \(U_{J+v}/U_J\) has denominator factors \(J+i\), \(1\le i\le v\). Each has valuation at most \(L\) since \(3(J+i)=B+N-(q-3i)\) and \(|q-3i|\le3C+3\). The interval estimate gives \(\vp(U_{J+v})\ge m-L\). For \(v>C+1\), the weight alone is at least \(2C+2\). These cases bound every term of every retained coefficient below by \(m-L\) in valuation, proving \eqref{content}.

The minimizing source may be too close to the terminal row for its coefficient to survive a scalar subtraction. Move it by
\[
 b=\cei{(\sigma+2L+1)/2},\qquad S=s_0+b,\quad e=J-S,\quad T_* =m+b+L.
\]
Since \(s_0\le C\), \(b\le\sigma/2+L+1\), \(\sigma\le3C/2\) by \eqref{loss}, and \(L\le C/2\) by hypothesis, we obtain \(S\le9C/4+1\). Meanwhile \(J-\lceil B/3\rceil=\lfloor(N+r)/3\rfloor-1\ge B/9-2>9C/4+1\). The moved source is therefore retained. Put \(e_*=J-s_0\). In
\[
 \frac{U_e}{U_{e_*}}=\prod_{i=0}^{b-1}\frac{e_*-i}{B+e_*-1-i},
\]
every numerator has valuation at most \(L\), since its triple equals \(B+N-(q+3s_0+3i)\), where \(0\le q+3s_0+3i\le3S-1<8(C+2)\). Using the upper interval bound now gives
\begin{equation}\label{anchor}
 \vp(3^S U_e)\le m+b+L=T_* .
\end{equation}

\subsection{Applying one inverse row to both columns}
For \(e\le x\le J\) set \(j_x=3x-B\). Sample the signed second column at degree \(3j_x\), which lies between 0 and \(3N<B\). Factoring the source \(a_y=3^{J-y}U_y\) from \eqref{cols} leaves the matrix entry
\[
 M_{xy}=\sum_{j}3^{j_y+2j-3j_x}
       \binom{y-j-1}{B-2y-1}\binom{j}{3j_x-2j}.
\]
The sum has \(j_x\le j\le j_y\) on ordinary support. Thus \(y\ge x\); on the diagonal only \(j=j_x\) occurs and the entry equals one. Off the diagonal the exponent is \(3(y-x)+2(j-j_x)\). The retained block through \(J\) is upper unitriangular, with \(v_3(M_{xy})\ge3(y-x)\). Its inverse has the same property: in a product along an increasing index path the distances sum to the total distance.

The crux is to use the same inverse row twice. Moving the witness by \(b\) costs valuation in the second column but ensures that even a fractionally scaled first column is more divisible. Apply the inverse row starting at \(e\). The retained part of the second column reduces to \(3^S U_e\). For a boundary source \(y=J+v>J\) its multiplier has valuation at least \(3(S+v)\). After incorporating \(3^{-v}U_{J+v}\) the boundary term has valuation at least \(3S+2v+\vp(U_{J+v})\). For \(1\le v\le C+1\), the excess over \(T_*\) is at least \(3s_0+2b+2-2L>0\), by the rising ratio above. For \(v>C+1\), it is at least \(3s_0+2b+C+4-L>0\), since \(m\le C\). This accounts for the full finite tail, including sources whose factored scale is fractional.

The same inverse row acts on the first column. The coefficients of \(\mathcal Q(T)^{-B}\), as a series in \(T\), are integral. A term \(T^j\) reaching degree \(3j_x\) must have \(j\ge j_x\); its contribution after scaling by \(3^N\) has valuation at least \(N+2j-3j_x\ge N-j_x=q+3(J-x)\). The inverse multiplier contributes another \(3(x-e)\). Hence the transformed first entry \(\widetilde A\) has valuation at least \(q+3S\). This compensation is why the two columns must be tested by the same row.

For any primitive subtraction, the aligned scalar is \(c=3^{\tau-\sigma}\lambda\). Even when \(c\) is fractional, \eqref{content} yields
\[
 \vp(c\widetilde A)-T_*
 \ \ge\ 3s_0+q+2b-\sigma-2L\ \ge\ 1 .
\]
By \eqref{anchor} the moved source has strictly lower valuation than this first-column contribution and every boundary term. Its valuation therefore survives in the transformed residual. An integral combination of original rows cannot have lower valuation than all those rows. Thus every \(G-cA\) has content at most \(T_*\), and the defining identity \(\tau+\beta=\max_{\lambda\in\Z_3}\ct(G-3^{\tau-\sigma}\lambda A)\) gives \(\tau+\beta\le T_*\). Subtract \(\Delta\) and use \(m\le C\), \(b\le\sigma/2+L+1\) and \(\sigma\le3\Delta/2\) to prove Proposition~\ref{shallowprop}.

\section{When a nearby parameter is deeply divisible}\label{deep}
Let \(D=18\ell+144\). When \(\kappa\ge D\), select a maximizing \(a\) and put \(M_c=B+N-a\), \(k=\vp(M_c)\). Then \(N=(M_c+a-r)/4\). The sign of the displacement \(a\) and the integrality of the quarter parameter \((a-r)/4\) specify the local estimate. All five inputs are earlier results of this investigation; their proofs and bounded-center certificates accompany this paper \cite{zero,negative,positive}. Table~\ref{centers} records the precise conclusions we use.

For \(a=0\) the zero-center law assumes \(B\ge2\), \(M_c=B+N\), and \(3^{k-2}>16C+20\), for all three phases \(r\). For \(a\ne0\) write \(x=|a|\), \(e'=M_c/3\), \(N=(M_c+a-r)/4\). Each nonzero-center theorem assumes \(M_c>0\), \(3\mid M_c\), \(0\le N<M_c\), \(r\in\{1,2,3\}\), \(B=3N+r\), and additionally \(12\mid M_c\) in the integer cases. Put
\[
 \omega=\vp\binom{M_c-1}{N},\quad\eta=\vp(U_{e'}),\quad
 L_{\rm loc}=\lceil\log_3(c(x+2))\rceil,\quad R_{\rm loc}=\lceil2x/3\rceil .
\]
The upper endpoint \(H_{\rm loc}\) of the retained degree window is specified for each case below. In this list alone, write \(l=L_{\rm loc}\), \(h=H_{\rm loc}\); \(c,f\) are logarithm constants and \(u\) is the additional weight allowance. Set
\[
 W=2k+\omega+\eta+h+10+u,\qquad j=J_{\rm loc}=\lfloor\log_3(f(x+W+h+2))\rfloor .
\]
All four inputs require \(\min(N,e')\ge4(x+W+h+2)\). Their remaining hypotheses are:
\begin{itemize}
\item Negative noninteger: \(c=f=10,\ h=27l+27,\ u=R_{\rm loc},\ k\ge8l+2j+10\). The certificate covers \(1\le x\le40\); the large-center proof starts at 41.
\item Negative integer: \(c=100,\ f=10,\ h=90l+90,\ u=R_{\rm loc},\ k\ge16l+2j+16\). The finite range is \(1\le(x+r)/4\le95\); the large-center proof applies from 96.
\item Positive integer: \(c=100,\ f=20,\ h=3a,\ u=0,\ k\ge6l+2j+10\). The proof reduces to a smaller input.
\item Positive noninteger: \(c=100,\ f=20,\ u=R_{\rm loc},\ k\ge14l+2j+14\). For \(1\le a\le86\) the certificate uses \(h=3a\). For \(a\ge87\) one has \(a\ge9l+6\) and uses \(h=\min(3a,27l+24)\).
\end{itemize}

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}ll l@{}}
\toprule
Displacement & Quarter parameter & Local conclusion\\ \midrule
\(a=0\) & any phase & \(\tau+\beta\le C+1\)\\
\(a<0\) & noninteger & \(\tau+\beta\le C+3L_{\rm loc}+3\)\\
\(a<0\) & integer & \(\tau+\beta-\Delta\le C\)\\
\(a>0\) & integer & \(\tau+\beta\le C\)\\
\(a>0\) & noninteger & \(\tau+\beta\le C+60\)\\ \bottomrule
\end{tabular}
\caption{Bounds at signed centers. The negative integer case uses compensation by the pair deficit.}\label{centers}
\end{table}

\paragraph{Why the depth enters the bound.}
At zero displacement the written local law \cite[\S1]{zero} gives
\(\Delta=\omega\), \(\tau=\eta\) and \(\beta=k-\mathbf1_{r=1}\).
The cancellation gain can therefore grow with the depth \(k\), but the valuation of the central binomial coefficient uses part of the same carry budget: \(\eta+k\le C+1\).
For example, the local law applies at \(B=1641\), where \(N=546\), \(r=3\) and \(B+N=2187=3^7\). Here \(C=7\), \(\omega=0\) and \(\eta=1\), giving \(\tau+\beta=8=C+1\). This example uses the written zero-center law below the input threshold of Theorem~\ref{global}.

At a nonzero center the issue is whether one scalar can cancel every retained coefficient. A nonzero two-row determinant detects a residual in at least one row for each scalar. At a negative integer center the columns share a factor of \(M_c\); division removes this factor from both columns, and the pair deficit compensates for the resulting valuation cost. At a noninteger center one must also control the first-order difference of the columns across the window. In each case the finite-row error must have valuation strictly above the detected residual.

\paragraph{Checking the local hypotheses.}
We verify that choosing the center this way meets the local hypotheses. For \(a=0\) the requirement is \(3^{k-2}>16C+20\), which follows from \(k\ge D\) and \(C+2\le3^\ell\). For \(a\ne0\) write \(e'=M_c/3\). We have \(0\le N<M_c\); when \((a-r)/4\) is integral, \(M_c\) is divisible by twelve. The source valuations \(\omega=\vp\binom{M_c-1}{N}\) and \(\eta=\vp(U_{e'})\) are bounded by \(C\): \(M_c-1\le Y\) and \(e'\le4B/9+8(C+2)/3\le(B-2)/2\). Thus \(0\le N\le M_c-1\) in the first binomial and \(0\le e'\le\lfloor(B-1)/2\rfloor\) in the second-column sum.

In the notation of the four nonzero-center proofs, \(L_{\rm loc}\le\lceil\log_3(100(|a|+2))\rceil\le\ell+7\), and the weight allowance \(R_{\rm loc}\le\lceil2|a|/3\rceil\le6(C+2)\). Logarithmic window lengths have \(H_{\rm loc}\le90L_{\rm loc}+90\le90(C+8)\le450(C+2)\). The positive integer window uses \(H_{\rm loc}=3a\le24(C+2)\). This last bound also covers the bounded positive noninteger case; its large-center window is at most \(3a\).
Consequently every local cutoff is bounded by
\[
 W\le2k+\omega+\eta+R_{\rm loc}+H_{\rm loc}+10\le465(C+2).
\]
The local log index \(J_{\rm loc}\) is the floor of a base-three logarithm with argument at most \(20(|a|+W+H_{\rm loc}+2)<3^9(C+2)\), so \(J_{\rm loc}\le\ell+8\). The strict inequality matters when rounding down. The ordinary binomial indices lie in their allowed ranges once
\[
 \min(N,e')\ge4(|a|+W+H_{\rm loc}+2).
\]
The right side is at most \(3696(C+2)\), whereas \(N\ge B/3-1\) and \(e'\ge4B/9-1/3-8(C+2)/3\) both exceed that number. The most demanding separation hypothesis is \(k\ge16L_{\rm loc}+2J_{\rm loc}+16\); the right side is at most \(18\ell+144=D\). The other thresholds are \(8L_{\rm loc}+2J_{\rm loc}+10\), \(6L_{\rm loc}+2J_{\rm loc}+10\), and \(14L_{\rm loc}+2J_{\rm loc}+14\). Thus Table~\ref{centers}, using \(\Delta\ge0\) where necessary, gives
\begin{equation}\label{deepbd}
 \tau+\beta-\Delta\le C+\max(1,3\ell+24,60).
\end{equation}

The local arguments protect a coefficient or a two-row minor. In the negative integer case the columns share a first-order factor and the deficit compensates for it. For noninteger centers the witnesses control the projective difference between the columns. In the cited written proofs, the bounded cases use finite data: the negative noninteger, negative integer and positive noninteger certificates cover respectively 90, 285 and 193 centers. The supplement identifies the case ranges, records, checkers and precise local statements. For example, in the negative integer case the finite range is \(A+r=4u\), \(1\le u\le95\), \(1\le r\le3\), with \(A=-a\). Two retained rows are enough. After scaling the local columns to integral entries, let \(\rho\) be the least first-column valuation on the two rows and \(\mu\) their determinant valuation. The certificate stores \(\mu\) as \texttt{scaled\_determinant\_valuation} and \(\rho\) as the sum of \texttt{first\_minimum} and \texttt{first\_scale}. Both valuations are determined modulo \(3^{64}\); the largest observed \(\mu\) is 22. Subtracting any multiple of the first column leaves that determinant fixed, so the best possible residual valuation on these rows is at most \(\mu-\rho\) in the scaled coordinates. The local proof removes the scales and controls the finite-parameter error by the support and separation hypotheses above. This explains how a bounded certificate can enter a bound for infinitely many inputs. The other local arguments and their distinct cutoffs are given in the cited proofs.

\section{The global bound and its sharp coefficient}
\begin{theorem}\label{global}
For \(B\ge3^{12}\),
\[
 \tau+\beta-\Delta\le C+36\ell+285,\qquad
 d_B\ge B/9-C-36\ell-286 .
\]
\end{theorem}
\begin{proof}
For \(C\ge512\), \(D-2=18\ell+142\le C/2\). At \(\ell=6\) use \(C\ge512\); for \(\ell\ge7\) its least possible \(C\) is \(3^{\ell-1}-1\), which starts at 728 and grows faster than \(36\ell+284\). If \(\kappa<D\) then \(L\le D-2\), so Proposition~\ref{shallowprop} gives the first inequality. Otherwise use \eqref{deepbd}.

For \(12\le C<512\) the earlier estimate \cite[eq.~(2)]{earlier} gives \(d_B\ge B/9-3C/2-7/9>0\). Positivity follows at \(C=12\) from \(B>(2/3)3^C\) and persists at every logarithmic step. The maximum in \eqref{loss} is therefore attained by its second entry. Checking \(B\) modulo 9 gives \(-4/9\le J-N-B/9\le2/3\), so the combined loss is at most \(3C/2+13/9\). Its excess over \(C\) is less than 285. Finally insert the first inequality in \eqref{loss} and use the lower rounding bound for \(J-N\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Since \(C=\log_3 B+O(1)\) and \(\ell=O(\log\log B)\), Theorem~\ref{global} makes the liminf at least \(-1\). For the other direction take \(n=4t\), \(t\ge2\), and
\[
 B=37(3^n-1)/80 .
\]
The first member \(n=8\) gives \(B=3034\) and \(d_B=332\). In base three, \(B\) has ternary block \(1101\) repeated \(t\) times. The exact family calculation \cite[(1) and \S\S2--6]{family}, with \(n=4r\) in its notation, gives \(d_B=(B-1)/9-n+3\). To see the mechanism, \(N=(B-1)/3\) and \(\vp(U_N)=0\), so the first primitive column is supported modulo three at \(B-1\). The central second-column binomial \(U_{4N/3}\) has valuation \(n-3\) by the ternary digit sums. After dividing out this power, a unique least-valuation term survives in degree \(B-4\); the other weights are controlled by consecutive factorial ratios in the cited calculation. The two primitive columns are thus independent modulo three and \(\beta=0\). This family loses digits in the second-column content alone. Now \(d_B-B/9=-n+26/9\) while \(\log_3 B=n+O(1)\), giving the opposite inequality.
\end{proof}

\section{Verification and scope}
The Lean proof starts from the gluing quotient and proves the exact lower limit in Theorem~\ref{main}. It verifies the five local bounds in the regime used by Theorem~\ref{global}: \(B\ge3^{12}\), an eligible maximizing center and depth \(k\ge D\). Section~\ref{deep} cites the written proofs for the broader local statements. For both negative-center cases, the written proofs use finite certificates and Lean gives uniform arguments.

GPT wrote the proofs and their Lean formalization. Claude reviewed the exposition. Codex prepared the manuscript and checked the formalization. The supplement at \url{https://doi.org/10.5281/zenodo.24723688} gives the statement map (\path{formal/CLAIM_MAP.md}), verification report (\texttt{VERIFICATION.md}) and the record under the author's AI Assisted Mathematical Research Public Release Standard (AIM-R v2.6) (\texttt{ASSURANCE.md}) \cite{aimr,guide}.

Sharper additive constants and the corresponding fluctuation for the larger exponent remain open. Original material is available under CC0~1.0. Corrections: \url{https://tally.so/r/XxVr7O}.

\end{document}